\documentclass[11pt]{article}
\usepackage[margin=25mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning}
\usepackage[hidelinks,pdftitle={Degree Four and Real Orthogonal Realization Spaces},
  pdfauthor={Chia Chuan Hsu}]{hyperref}

\title{Degree Four and Real Orthogonal Realization Spaces\\[3pt]
\large Nodal examples and universality of pointed schemes}
\author{Chia Chuan Hsu}
\date{5 December 2026 \quad$\cdot$\quad Version 3}
\newtheorem{theorem}{Theorem}

\begin{document}
\maketitle

\begin{abstract}
We study finite graphs whose vertices are labelled by pairwise
distinct directions in \(\mathbb{RP}^2\), with perpendicularity
required exactly at edges. We exhibit real transverse nodes at
maximum degree four, including an explicit rational point of a
24-vertex graph derived from a published rank-three matroid
catalogue. We also prove that at maximum degree four, finite
connected bipartite graphs without four-cycles realize every
pointed real germ of a scheme of finite type over \(\mathbb Z\) or
\(\mathbb Q\), up to a smooth factor. The proof identifies reversible
local coordinate charts in bounded-degree arithmetic incidence
cells and their two-center wires. For connected subcubic graphs,
the local equations can be reduced to at most one equation on a
smooth chart. Exact rational evidence and Lean 4 address specified
parts of the constructions.
\end{abstract}

\section{Setting and related results}

For a finite simple graph \(G\), let \(\mathcal O_G^{\mathrm{faith}}\)
be the open in the edge-equation subscheme of
\((\mathbb P^2)^{V(G)}\) where no two labelled directions coincide
and \(v_i^\top v_j\) is nonzero for each nonedge with distinct
endpoints. These are scheme opens. They do not change the local
ring at a faithful point. With real coefficients this is the
scheme of exact orthogonality for real projective directions.
The unquotiented space includes changes of projective frame acting
contragrediently on the two parts of a bipartite incidence graph.

Lee and Vakil give scheme-theoretic incidence universality without
the degree restriction used here \cite{lv}. Our earlier
orthogonal-realization argument transfers incidence germs to
faithful orthogonality without a maximum-degree bound \cite{ortho}.
Our bounded-degree arithmetic construction establishes a realizability
reduction in the countable setting \cite{bd}. The present local
coordinate proof accounts for the scheme structures of finite
compiled instances, including their nilpotents. This supplies the
maximum-degree bound in the pointed characteristic-zero setting
stated in Section~\ref{sec:universal}.

Corey and Luber classify singular rank-three matroid realization
spaces on twelve elements over \(\mathbb C\) and provide data
\cite{coreyluber}. Section~\ref{sec:prior-node} uses their catalogue.
Its exact rational point and local chart keep the small example
separate from the new transfer theorem. Berman et al.\ study the
projective incidence Jacobian and stresses, including classical
Pappus dependencies and the distinction between rigidity and
infinitesimal rigidity \cite{projective}. A redundant incidence
can give a row dependence at a smooth point. We use reversible local
coordinates to verify the actual singularities below.

\section{A rational node from the matroid catalogue}\label{sec:prior-node}

Take the rank-three matroid in row 67 of the public Corey--Luber
\href{https://github.com/dcorey2814/matroidRealizationSpaces/blob/9b1a60a9785a7be75819091c550df44ac64b6557/d3n12/singular_3_12.dat\#L67}{catalogue} \cite{coreyluber}.
Rows encode bases in reverse lexicographic order by the largest, middle,
then smallest member of a triple. The bipartite graph has one vertex per
point and one per maximal line with at least three points. Its incidence
supports, in order, are
\[
\begin{array}{c|rrrrrr}
 &L_1&L_2&L_3&L_4&L_5&L_6\\
\text{points}&1234&156&257&358&459&2,6,10\\[2pt]
\hline
 &L_7&L_8&L_9&L_{10}&L_{11}&L_{12}\\
\text{points}&7,8,10,12&6,7,11&8,9,11&1,10,11&3,9,12&4,11,12
\end{array}
\]
The graph has 24 vertices, 38 edges and maximum degree four. It is connected,
and no two line supports share two points, so there is no four-cycle.
We derive a real rational node explicitly below. The underlying matroid
and its classification as singular over the complex numbers are due to
Corey and Luber.

\paragraph{Reversible chart.}
Near the specified witness, points \((P_1,P_2,P_7,P_{10})\) form an
ordered projective frame. Normalize them to
\(e_1,e_2,e_3,(1,1,1)\), respectively. Let
\(P_5=(0,-x,1)\), \(P_3=(-y,1,0)\) and \(P_4=(-z,1,0)\). Their one
incidence per point is with \(L_3,L_1,L_1\), respectively. The other
positions are determined by the cross products below, read from left to
right and then from top to bottom. A cross product of points is the normal
of their join and a cross product of line normals is their intersection.
\[
\begin{array}{lll}
L_1=P_1\times P_2 & L_3=P_2\times P_7 & L_6=P_2\times P_{10}\\
L_7=P_7\times P_{10} & L_{10}=P_1\times P_{10} & L_2=P_1\times P_5\\
P_6=L_2\times L_6 & L_8=P_6\times P_7 & P_{11}=L_8\times L_{10}\\
L_4=P_3\times P_5 & P_8=L_4\times L_7 & L_9=P_8\times P_{11}\\
L_5=P_4\times P_5 & P_9=L_5\times L_9 & L_{11}=P_3\times P_9\\
P_{12}=L_7\times L_{11} & L_{12}=P_4\times P_{11} &
\end{array}
\]
At the witness the inputs of each cross product are distinct projective
directions, so at least one corresponding minor is a unit on the chart.
Each cross product therefore solves exactly the two declared incidence
equations for its output, including over the localized coordinate ring.
The three free-point formulas solve the one remaining defining incidence
per free point, with the last coordinate of \(P_5\) and the second
coordinates of \(P_3,P_4\) nonzero. These steps exhaust 37 incidence
equations. The remaining one is
\[
\begin{aligned}
P_{12}^{\top}L_{12}&=A(x,y,z)B(x,y,z),\\
C&=-x(x+1)yz+y+1,\\
A&=C-x(x+2)z+xy, & B&=C-x(x+1)y.
\end{aligned}
\]
The Lean module verifies the identity for the raw cross products as
displayed, with no omitted factor.

\paragraph{Faithful rational witness and local dimensions.}
Take \((x,y,z)=(-2,-1/3,-2)\). Apply the matrix
\[
T=\begin{pmatrix}-1&-1&0\\-1&-1&-1\\0&-1&-1\end{pmatrix}
\]
to the point representatives and \(T^{-\top}\) to the line normals.
The transformed rays have these primitive integer representatives.
\begin{center}
\begin{tabular}{rll@{\qquad}rll}
\toprule
\(i\)&\(P_i\)&\(L_i\)&\(i\)&\(P_i\)&\(L_i\)\\
\midrule
1&\((1,1,0)\)&\((1,-1,0)\)&7&\((0,1,1)\)&\((1,-2,2)\)\\
2&\((1,1,1)\)&\((3,-3,1)\)&8&\((2,1,0)\)&\((1,-3,3)\)\\
3&\((4,4,3)\)&\((0,1,-1)\)&9&\((5,6,4)\)&\((4,-8,7)\)\\
4&\((3,3,1)\)&\((3,-6,4)\)&10&\((2,3,2)\)&\((2,-2,1)\)\\
5&\((2,3,3)\)&\((6,-7,3)\)&11&\((3,5,4)\)&\((2,1,-4)\)\\
6&\((3,4,3)\)&\((1,0,-1)\)&12&\((6,8,5)\)&\((7,-9,6)\)\\
\bottomrule
\end{tabular}
\end{center}
The rational certificate checks all 276 pairs for nonproportionality and
orthogonality exactly at the declared edges. The faithful realization
space is open inside the edge-equation scheme, so these additional
inequalities survive on a neighborhood. The matrix transformation and
projective-frame normalization preserve incidence equations.

Both \(A\) and \(B\) vanish at the witness, where \(A_y=B_y=3\).
The difference \(A-B=x(x+2)(y-z)\) has \(x\)-derivative \(-10/3\)
there. Hence the map \((x,y,z)\mapsto (A,B,z+2)\) has determinant
\(-10\) and gives real analytic coordinates by the inverse function
theorem. The normalized germ is \(ab=0\) times a smooth one-dimensional
factor. Restoring the eight projective-frame coordinates gives a
transverse node times a smooth nine-dimensional factor. The unquotiented
local dimension is ten and the embedding dimension is eleven. Both real
branches pass through a realization with all constraints faithful.

\section{An independent node from the arithmetic cells}\label{sec:circuit-node}

Take two multiplication cells reading \(X,1-X,U\) and
\(Y,1-Y,V\), respectively, with their intended relations
\(U=X(1-X)\), \(V=Y(1-Y)\). Each of the two named quantities \(X,Y\)
has one copy cell feeding the two input ports of its multiplication
cell. One wire for each input pair exchanges the zero and one marks.
A fifth wire equates the two output scalars. At
\(X=Y=1/2\) the output is \(1/4\). All used marks avoid \(0,1,\infty\),
and the supplied rational certificate checks the required chart units.

\begin{center}
\begin{tikzpicture}[node distance=9mm and 14mm,
  box/.style={draw, rounded corners, inner sep=5pt, align=center},
  wire/.style={-{Latex[length=2mm]}}]
 \node[box] (X) {Copy \(X\)};
 \node[box,below=of X] (Y) {Copy \(Y\)};
 \node[box,right=32mm of X] (F) {\(U=X(1-X)\)};
 \node[box,right=32mm of Y] (G) {\(V=Y(1-Y)\)};
 \draw[wire] (X.east) to[out=15,in=165] node[above] {\(X\)} (F.west);
 \draw[wire] (X.east) to[out=-15,in=195] node[below] {\(1-X\)} (F.west);
 \draw[wire] (Y.east) to[out=15,in=165] node[above] {\(Y\)} (G.west);
 \draw[wire] (Y.east) to[out=-15,in=195] node[below] {\(1-Y\)} (G.west);
 \draw[wire] (F.east) to[out=20,in=-20,looseness=1.4]
     node[right] {\(U=V\)} (G.east);
\end{tikzpicture}
\end{center}

Using the charts in Section~\ref{sec:universal}, the scalar
equation is exactly
\[
 X(1-X)-Y(1-Y)=(X-Y)(1-X-Y)=0.
\]
With \(u=X-Y\), \(v=1-X-Y\), the inverse is
\(X=(1+u-v)/2\), \(Y=(1-u-v)/2\). The two multiplication
frames contribute \(16\) free coordinates, the two copy cells \(22\),
and the five wires \(15\). Thus the germ is a node times a smooth
53-dimensional factor. It has dimension \(54\) and embedding
dimension \(55\). Each branch is present and its tangent velocity
has one of the two independent axial directions. Their sum is
not a tangent velocity of any differentiable arc in the node.

\begin{center}
\begin{tabular}{lr}
\toprule
Vertices & 143\\
Edges & 232\\
Maximum degree & 4\\
Ambient projective dimension & 286\\
Local dimension & 54\\
Tangent dimension & 55\\
Jacobian rank & 231\\
\bottomrule
\end{tabular}
\end{center}

The rational checker rebuilds the named cells and wires, verifies
every incidence and nonincidence, and checks the projective chart
units before and after the dual shear. Rank \(231\) over each of two
prime fields gives an independent lower bound on the rational
Jacobian rank. The local isomorphism establishes equality with
that bound and proves singularity.

\section{Degree-four universality over a real point}\label{sec:universal}

\begin{theorem}[Pointed universality in degree four]\label{thm:universal}
Let \(X\) be a scheme of finite type over \(\mathbb Z\) or
\(\mathbb Q\), and let \(x\in X(\mathbb R)\). There is a finite
connected bipartite graph \(G\) of maximum degree four, without a
four-cycle, with a faithful realization \(v\) by pairwise distinct
directions in \(\mathbb{RP}^{2}\), such that
\[
  \widehat{\mathcal O}_{\mathcal O_G^{\mathrm{faith}},v}
    \cong \widehat{\mathcal O}_{X_{\mathbb R},x}
          [[z_1,\ldots,z_D]]
\]
for some finite \(D\). In fact there is a chart which is open in the
product of a neighborhood of \(x\) with affine \(D\)-space over
\(\mathbb R\). If \(x\) comes from a rational point, the chart and \(v\)
can be chosen over \(\mathbb Q\). Here \(\mathcal O_G^{\mathrm{faith}}\)
is the incidence-equation scheme with the distinctness and faithfulness
open conditions. In particular, its local scheme keeps any nilpotents
of the prescribed singularity.
\end{theorem}

\paragraph{Positive arithmetic at the chosen point.}
Take an affine neighborhood of the image of \(x\) and a finite list of
polynomial equations presenting it, with denominators cleared over
\(\mathbb Q\) if needed. Translate each variable by an integer so that
its new value is greater than \(1\) at \(x\). Multiply an equation by
\(2\) and move negative monomials to the other side. Add \(2\) to
both sides. Every nonzero coefficient on either side is a positive
even integer, and each side is computed by additions and
multiplications from variables and the constant \(2\). Constant
terms use positive even integers, all built from the same constant
gate \(2\). At \(x\), every input and
intermediate value of this program is greater than \(1\). The circuit
scheme uses variables for intermediate values and equates the
two output values for each original polynomial equation. Its
projection to the original variables is an isomorphism, since
intermediate values are defined recursively by equations monic
and linear in the output. Multiplication of the original equations
by \(2\) does not change the ideal over \(\mathbb R\) or \(\mathbb Q\).
A free variable with no gate can be hosted by a copy cell.

\paragraph{Cell coordinates as local isomorphisms.}
We use the marked incidence cells and degree accounting of the
bounded-degree arithmetic construction~\cite[Sections 4--5]{bd}.
The local-ring inverses are described here.
Each port carries ordered marks \(0,\infty,1,s\), with
\(s\notin\{0,1,\infty\}\). Each geometric calculation below is made
on projective affine charts and with the indicated minors inverted.
Thus the inverse calculations apply over local rings as well as to
field-valued points. In particular, the unit-minor calculation solves
the two incidence equations for joins and meets over these rings.

\begin{enumerate}
\item A multiplication cell uses a noncollinear triangle and a
reference line meeting each side away from the vertices. These data
are uniquely the projective transform of the coordinate triangle
and a fixed reference line. Indeed, after taking a homogeneous
basis from the vertices, the nonzero coefficients of the reference
line fix the three relative rescalings. These frame data give an
eight-dimensional open coordinate patch of \(\operatorname{PGL}_3\).
In that frame the variable pins are
\([0:1:s], [t:0:1], [u:-1:0]\). The last line is the join of the
first two variable pins. Incidence of the third pin gives exactly
\(u=st\), by the \(3\times3\) determinant. The cell chart is the
product of the scalar multiplication scheme and the frame patch,
with the declared open conditions.

\item In the constant-two cell, the projective frame \(O,E,N,T\)
is free near the specified placement. The other labels are recovered
by joins and meets from this frame, using the incidence rows of the
existing construction. In particular, the auxiliary points are
\(I=OE\cap NT\), \(J=ON\cap ET\), \(D=EN\cap IJ\), and
\(B=OE\cap TD\), where juxtaposition denotes a join. The remaining mark reads \(2\) identically.
This gives an eight-dimensional frame patch over the constant
scalar condition.

\item In a copy cell, choose the center, the three marked lines
of its pencil, and the three carriers. The three marked lines are
distinct and give a projective coordinate on the pencil. The value
line is the member with coordinate \(s\). Every pin is its indicated
pencil line's intersection with its carrier. Conversely the frame
and \(s\) are recovered from the center, carrier and line labels.
Thus the scalar condition is equality of the three port values.
The free coordinates have dimensions \(2\), \(3\) and \(6\),
respectively, for the center, pencil marks and carriers. After
trivializing the pencil over an affine center chart the smooth
factor is open in affine \(11\)-space.
\end{enumerate}

An addition gate is implemented by two multiplication cells and a
fresh scalar \(a\), with equations
\[
       s=ua,\qquad t=u(1-a).
\]
The second occurrence of the \(a\)-wire exchanges the \(0\) and \(1\)
marks. At the chosen scalar point \(u=s+t>0\), \(a=s/u\) and
\(1-a=t/u\) are both strictly between zero and one. Inverting the unit
\(u\), elimination of \(a\) gives precisely \(u=s+t\) over the
local coordinate ring. Hence this replacement preserves the
addition scheme in the chart.

\paragraph{The wire chart and its inverse.}
Suppose the two ports have carriers \(L,R\). Work in the open set
where the carriers are distinct and their pins avoid their mutual
intersection. The wire has two centers \(P,S\), its middle carrier
\(M\), four middle pins and eight joining lines. On the open set
where the centers avoid their adjacent carriers, both projections
are isomorphisms of projective lines. Their composition matches the
four ordered pins. With \(0,\infty,1\) used as a frame on each
carrier, the unique projectivity matching the first three is the
identity in those coordinates. Consequently matching the fourth
gives equality of the two scalars. These are identities for the
projective-line automorphisms over the open base. For example, an
invertible \(2\times 2\) matrix fixing \(0,\infty,1\) has off-diagonal
entries zero and equal diagonal entries after these chart
normalizations.

Over the endpoint equality scheme, choose a common affine parameter
\(t\) having the four matched marks and the two intersections with the middle
carrier finite near the reference placement. A fixed change of
parameter avoids this finite set at infinity. Choose compatible
homogeneous representatives \(p(t)=p_0+tp_1\) and
\(q(t)=q_0+tq_1\) for \(L\) and \(R\). Unit minors choose these
representatives regularly near the marked endpoint frames. For
three free parameters \(a,b,\lambda\), use
\[
\begin{split}
 M&=\operatorname{join}(p(a),q(b)),\\
 P&=p(b)+\lambda q(b),\qquad
 S=p(a)+\lambda q(a),\\
 r(t)&=(b-t)p(a)-\lambda(t-a)q(b).
\end{split}
\]
Away from the degenerate loci in the placement, the middle points
are \(r(t_i)\), where the \(t_i\) are the common pin parameters.
The identities
\[
    r(t)=(b-a)p(t)-(t-a)P
        =(b-t)S-\lambda(b-a)q(t)
\]
prove all wire incidences over the coordinate ring. The eight line
labels are recovered as joins with the corresponding centers.

Conversely, recover \(a,b\) from \(L\cap M=p(a)\) and
\(R\cap M=q(b)\). The second projection fixes \(q(b)\), so the
first sends \(p(b)\) to \(q(b)\), by the composition in the matched
coordinate. Thus \(P\) lies on their joining line. Both coefficients
in this basis are units near the chosen placement, because
\(P\) avoids the adjacent carriers. Normalize the coefficient of
\(p(b)\) to one and read \(\lambda\) as the other coefficient.
The first projection then determines each middle pin by a meet.
The second center is the intersection of the joins of two distinct
middle pins with their mates. The joining lines are distinct
because otherwise they would contain both middle pins and their
mates, forcing the distinct carriers \(M,R\) to coincide. The
displayed formula for \(S\) satisfies those two incidences, so it
agrees with the recovered center. The inverse uses unit minors
throughout. This identifies the wire chart with an open of affine
three-space over the endpoint equality scheme. Matched marks
remain at distinct projective rays on different carriers.

\paragraph{Assembly and degrees.}
For each real scalar name, place its occurrences on separate cells
and join them using a chain of three-port copy relays, one
occurrence per relay. Each relay uses at most one port to the
predecessor, one to the successor and one to the occurrence.
Repeated arguments use separate occurrences. The equality equations
on a chain eliminate all corresponding scalar copies from the
local coordinate ring. Equality of circuit output values is
implemented by one shared scalar name. Replace each addition by
the two multiplication cells described above. If needed, include a
constant-two cell to ensure that the graph attains degree four,
and use the finite connecting rail from the existing construction.
Each rail point is free in its projective plane chart, and each rail
line is the join of two specified points.

The only shared pins of two distinct ports in one base cell are
triangle vertices, which have two internal incidences and get at
most two connector lines. A designated rail attachment is a pin
with two internal incidences and at most one connector line. The
two other heavily incident marks in the constant-two cell have
three internal incidences and at most one connector line. Each
copy center has four internal incidences. Middle wire carriers
and the two wire centers have four incidences each. Each wire
line has three. Rail point degrees are at most three. This gives
the claimed maximum degree, and the rail makes the graph connected.

At the specified admissible scalar values, independently placed
base cells can be moved by projective transformations to avoid
each other. We use the following placement consequence of
\cite[Lemma 4]{bd}. In an existing finite faithful incidence
arrangement, take two distinct carriers with four matched pins
on each and no pin on the opposite carrier. If the marked
coordinates agree, the two-center wire extends the arrangement
faithfully without moving any old object, with a rational
extension at rational data. Indeed the placement parameters used
above delete finitely many proper polynomial zero sets. With
independent base frames the opposite-carrier exclusions hold,
so even a wire in a cycle can be added in the already placed
configuration. Choose the rail points outside old lines and the lines joining an
attachment to any other old point. When placing successive rail
points, also exclude the lines that would make a new rail line hit
an unintended old point or a previously placed rail point. Thus there is an exact incidence placement
where every chart used above applies. For rational scalar values
these choices are rational, since a nonempty open of affine space
over an infinite field has rational points over that field.
The exact incidence graph is bipartite and has no four-cycle,
because two distinct lines cannot contain the same two distinct
points.

A point of the plane is represented by its homogeneous vector and
a line by the vector of coefficients of its equation. Their
incidence is their dot product being zero. A projective change
acts on the point vectors and the line coefficient vectors by
inverse-transpose matrices relative to one another. The dual shear of \cite[Lemma 1]{ortho} makes every same-family
pair nonorthogonal and avoids all point/line ray coincidences,
while leaving precisely the intended mixed incidences. It acts by
\(I+tuv^{\mathsf T}\) on points and its inverse transpose on lines,
where \(u\cdot v=0\). This is an invertible change of projective
coordinates, including on the incidence scheme. This change
can be rational at rational data. Faithfulness and ray
distinctness then impose open conditions on the graph's
incidence scheme. The chart above therefore survives at a
faithful point of the orthogonal realization scheme.

\paragraph{Local product.}
The cell charts may be taken over the product of the scalar records
before wire assembly. Each wire introduces an open affine
three-dimensional factor over the scalar equality it enforces.
After eliminating copies, addition auxiliaries and ordinary gate
outputs, the scalar equations are exactly those of \(X\), with
localization at the admissible point. All auxiliary factors remain
open conditions in a product with affine space. If
\(N_\times,N_2,N_{\mathrm{copy}},N_{\mathrm{wire}},N_{\mathrm{rail}}\)
count multiplication cells, constant cells, copy cells, wires and
rail points, respectively, the dimension of the free factor is
\[
 D=8N_\times+8N_2+11N_{\mathrm{copy}}
   +3N_{\mathrm{wire}}+2N_{\mathrm{rail}}.
\]
The product describes the full local equation scheme and yields
the asserted isomorphism of completed local rings.

\section{The degree threshold for connected graphs}
\begin{theorem}[Subcubic limitation and minimum degree bound]\label{thm:degree}
For a connected graph of maximum degree at most three, at every faithful
real point the completed local ring is a quotient of a real formal power
series ring by at most one equation. Thus its embedding dimension minus
its Krull dimension is at most one. In conjunction with
Theorem~\ref{thm:universal}, four is the least maximum-degree bound
for the stated pointed universality among connected graphs.
\end{theorem}

At a real realization choose unit representatives \(p_v\).
A linear dependence among rows of the edge-equation Jacobian
assigns coefficients \(\lambda_{vu}\) to edges such that
\[
         \sum_{u\sim v}\lambda_{vu}p_u=0\quad\text{for each vertex }v .
\]
The sum belongs to the tangent plane \(p_v^\perp\). Its dot
products with every tangent variation vanish if and only if the
sum does. Distinct directions imply that any pair of neighbors
has independent representatives. At a vertex of degree at most
three, if one incident coefficient is zero then all are zero.
At vertices of degree at most two, all incident coefficients are
zero without that premise.

For a connected nontrivial subcubic graph, the kernel of evaluation
of a stress at a fixed edge is therefore zero, by propagation along
edges. Its dimension is at most one. A vertex of degree at most two
forces every stress to vanish. The one-vertex graph has no equations.
Use the implicit function theorem on a full-rank subset of the edge
equations in a projective coordinate neighborhood. Eliminating those
equations leaves zero or one equation in smooth coordinates.
On completed local equation rings, the remaining function is either
zero or defines a hypersurface. The embedding dimension minus the
Krull dimension is therefore at most one. This dimension refers to
the local ring of equations. This difference is unchanged by taking a
product with a smooth factor. For example the pointed scheme
\(\{ab=cd=0\}\subseteq\mathbb A^4_\mathbb R\) has difference two.
Consequently maximum degree four is the least bound for the pointed
universality proved here within connected graphs.

\section{Certificate coverage}
\href{https://github.com/easyvibecoding/math/tree/c4e2e975ed7f5fb04cdf14f9c514241e4cf126eb/research/degree-four-orthogonal-singularities}{Pinned source, rational witnesses, and Lean proofs}. From the checkout root run
\begin{verbatim}
topic=research/degree-four-orthogonal-singularities
python3 -B "$topic/prior-matroid/verify_matroid_node.py"
python3 -B "$topic/construct/witness.py" \
  --check "$topic/construct/witness.json"
lake env lean -DwarningAsError=true "$topic/NodeGerm.lean"
lake env lean -DwarningAsError=true \
  "$topic/prior-matroid/MatroidNode.lean"
\end{verbatim}

The project supplies the rational tables, reconstruction programs
and Lean 4 sources. Lean verifies the concrete integer edge and
nonedge relations and projective inequalities for the 24-vertex
example, its coordinate factorization and determinant, and the
arithmetic node normal form and two-axis velocity obstruction.
The scheme-local identifications and the general universality
theorem use the written proof. The arithmetic node and the
catalogue-derived node are explicit instances. We do not optimize
their size. The finite graph statement is about germs over
real points of integer or rational schemes.

\paragraph{AI use.}
OpenAI Codex assisted with literature checking, derivations,
implementation, Lean formalization, and manuscript preparation.


\begin{thebibliography}{9}
\bibitem{lv} S. H. Lee and R. Vakil. Mn\"ev--Sturmfels universality
for schemes. \href{https://arxiv.org/abs/1202.3934}{arXiv:1202.3934}.
\bibitem{ortho} C. C. Hsu. Orthogonal Realization Spaces and the
Cubic Grid Conjecture. \href{https://hexagonmath.org/2612.00181v1}{Hexagon 2612.00181}.
\bibitem{bd} C. C. Hsu and GPT-6.2 Sol. The Compactness Threshold for
Countable Orthogonal Graphs, Zenodo v2, 2026. Lemma 4 and
Sections 4--5. \href{https://doi.org/10.5281/zenodo.24692580}{DOI 10.5281/zenodo.24692580}.
\bibitem{coreyluber} D. Corey and D. Luber. Singular matroid realization
spaces. \href{https://arxiv.org/abs/2307.11915v2}{arXiv:2307.11915v2},
with its \href{https://github.com/dcorey2814/matroidRealizationSpaces}{companion data}.
\bibitem{projective} L. W. Berman et al. Counting for rigidity under
projective transformations in the plane.
\href{https://arxiv.org/abs/2503.07228}{arXiv:2503.07228}.
\end{thebibliography}
\end{document}